\documentclass[10pt,a4paper,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\title[Multiple exchange]{Multiple exchange with the two largest products for weak matroids over triangular hyperfields}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Multiple exchange with the two largest products for weak matroids over triangular hyperfields}}
\begin{document}
\begin{abstract}
For two bases and any prescribed partition of the first, we prove a power-sum exchange inequality with no multiplier. Only the two largest terms are needed. The exponent is polynomial in the number of differing elements and independent of the matroid and the weights. For a prescribed block of size $a$ with complement of size $b\ge a$, the best base-two logarithmic loss for the maximum is between $qab$ and $qab+O(qa^2)$, where the $1/q$ powers of the weights satisfy the three-term triangle inequalities. Thus the leading constant is sharp for $a=o(b)$. We also obtain a simultaneous exchange bound from the correlation of the final pair in every external field, even when a power sum without a multiplier is impossible. For allocating a set among several weighted matroids, a single price vector controls every replacement. The exponent of the gap between the first two allocations is sharp even for partition matroids.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begingroup\small\setlength{\tabcolsep}{4pt}
\noindent\begin{tabularx}{\linewidth}{@{}p{.27\linewidth}Xl@{}}\toprule
Assumption & Conclusion & Result, proof\\\midrule
Three-term triangles & Multiple exchange with no multiplier. & \linkpf{weak}\\
A bound on every last pair & A maximum inequality for all partitions. & \linkpf{pair}\\
Several matroids & Prices with a sharp power of the allocation gap. & \linkpf{price}\\
Individual labels & Joint prices with different bounds for different labels. & \linkpf{cost}\\
A prescribed split & Two orders of exchange give independent replacement sets. & \linkpf{greedy}\\
\bottomrule
\end{tabularx}\endgroup
\par\medskip

\section{Exchange of several blocks}
Let $w$ be positive on the bases of a finite matroid and zero on the other sets of the same size. In a contraction leaving two choices write $W_{ij}=w(I+i+j)$, with zero on repetitions. By a weak triangular weight with parameter $q>0$ we mean that $v=w^{1/q}$ obeys
\begin{equation}\label{three}
   V_{ef}V_{ij}\le D(V_{ei}V_{fj}+V_{ej}V_{fi}),\qquad D=1,
\end{equation}
for every four distinct elements in every such contraction, where $V$ is the array for $v$. We also use \eqref{three} with $D\ge1$. This is the three-term condition of Baker, Huh, Kummer and Lorscheid \cite{bhkl} in the power convention. Positive external fields preserve it.

Contract the common elements of two bases to get disjoint bases $X,Y$ of size $n$. Keep their inherited weights. Partition $X$ into $k\ge2$ nonempty blocks $E_i$ of sizes $a_i$. For each ordered partition $T$ of $Y$ of the same sizes put
\[
 L=w(X)w(Y)^{k-1},\qquad
 P_T=\prod_i w(E_i\cup(Y\setminus T_i)),\qquad
 M=\sum_{i<j}a_i a_j.
\]
Use the parameters
\[
 d=n-\max_i a_i,\quad c=\min(n,2d),\quad s_i=\min(a_i,n-a_i),
 \quad H=\sum_i s_i\le 2d .
\]
Write $\log$ for natural logarithms. Put
\[
 U_D=\left(M+\sum_i\binom{s_i}{2}\right)\log(2D)
                 + H\left(4\log c+2c\log D\right).
\]

\begin{theorem}\label{weak}
For weak triangular weights,
\begin{equation}\label{bounds}
  L\le e^{qU_1}\max_T P_T,\qquad
  L\le\left(\sum_T P_T^{1/p}\right)^p\quad(p\ge q p_0),
\end{equation}
where one may take
\[
 p_0=\max\left\{
  \frac{U_1}{\log(3/2)},\, 2cn,\,
  \frac{2c}{\log 2}\left(nd\log n+4\log c+\frac{d-1}2\log 2\right)
 \right\}.
\]
In the second inequality it suffices to sum over the two largest terms. In particular a unique feasible partition satisfies $L\le P_T$.
\end{theorem}

The order of the displayed exponent is at most $O(nd^2\log n)$. One can replace $n$ in the terms $2cn,nd\log n$ by $(n-1)/\log_2 n$ using the sharp single exchange inequality \cite{ex}, giving $O(nd^2)$. Indeed $(h-1)/\log_2 h$ is increasing for $h\ge2$, so that a common power with this improved denominator works at each pivot in the list below. We prove the displayed version from the local triangles directly. For two blocks, $d=a\le b$, the upper logarithmic loss divided by $q$ is at most
\[
                 ab\log2+a(a-1)\log2+8a\log(2a).
\]
The example with all cross distances one and all distinct within-side distances $\sqrt2$, with $w$ the product of the $q$th powers of distances, has $L/P_T=2^{qM}$ for every partition. Indeed the opposite distance products satisfy the triangle inequalities, fixed labels contribute fields, and each crossing contributes two before taking the power. This proves the claimed asymptotic sharpness. The full power-sum formula for pair products in \cite{dist} is stronger for that class.

\begin{theorem}\label{pair}
Suppose that in every last link and every positive field $t$, the law on ordered pairs proportional to $t_i W_{ij}t_j$ satisfies
\[
        \Cov(f(i),f(j))\le\lambda\Var f(i)
               \qquad(0\le\lambda<1)
\]
for every real $f$. Then $L\le e^{2U_D}\max_T P_T$ with $D=(1+\lambda)/(1-\lambda)$. In particular the bound holds at $D=1$ for Lorentzian basis laws, which also satisfy the second inequality of \eqref{bounds} with $q=2$.
\end{theorem}

For comparison, \cite[Theorems 1 and 6]{ex} treats single exchanges on weak input and uses Lorentzianity for its simultaneous coefficient estimates. A bound on an allocation sum with a multiplier does not by itself control a second product tending to zero. The weak hypothesis also allows positive eigenvalues beyond the Perron root. Split six labels into two triples, with pair weight two within each triple and one across. The opposite products for the square roots are tied or have values $2,1,1$, so $q=2$ works. The two group-constant eigenvalues of the weight matrix are $4\pm3$, both positive.

The single-pivot results of \cite{ex,last}, including the dependence on the number of partners, remain sharper in their range. Even a positive allowance arbitrarily close to zero in Theorem~\ref{pair} admits no finite multiplier-free exponent in general \cite{last}. On two binary slots give the two equal choices weight $D$ and the other two weight one. Indeed the rectangular odds ratio is $D^2$ and the absolute correlation between the two Bernoulli choices in every field is at most $(D-1)/(D+1)$: with cell weights $a,b,c',d'$ use
$\sqrt{(a+b)(c'+d')(a+c')(b+d')}\ge(\sqrt{ad'}+\sqrt{bc'})^2$
in the correlation formula. The ordered pair also has the antisymmetric slot eigenvalue $-1$, and on the two centred slot functions its eigenvalues are plus and minus this correlation. The only feasible exchange loses $D^2$. The full-support examples of \cite{last} give the same obstruction at each fixed finite exponent.

Multiple exchange for valuations satisfying the tropical Pl\"ucker relations follows from the work of Murota \cite{mu}. The allocation proof below uses the exchange graph and prices of valuated intersection \cite{mi}. The use of a shortest violating cycle and the comparison of a whole replacement with its matched entries have a determinant precedent in Brown, Laddha, Pittu, Singh and Tetali \cite[Lemma 2]{bl}. We obtain these estimates from local inequalities on weights, without a representation by vectors. Keeping track of the second best partition is needed even for the qualitative assertion that some finite exponent works.

\section{One element and two orders of replacement}
Use $v$ satisfying \eqref{three}. In this section all weights and ratios are for $v$. For bases $A,B$ differing in $h$ elements on each side and $e\in A\setminus B$, put
\[
       L'=v(A)v(B),\qquad P_i'=v(A-e+i)v(B-i+e)
                    \quad(i\in B\setminus A).
\]
\begin{lemma}\label{pivot}
One has $L'\le (2D)^{h-1}\max_i P'_i$. When $D=1$ and $h\ge2$ one also has $(L')^{1/t}\le\sum_i(P'_i)^{1/t}$ for $t\ge h-1$.
\end{lemma}
\begin{proof}\prf{pivot}
The maximum bound follows by induction. For $h=1$ there is equality. Otherwise choose $f\in A\setminus(B+e)$ and write
\[
 a_i=v(A-e+i),\quad u_j=v(A-f+j),\quad b_i=v(B-i+e).
\]
Induct on $A-f+j,B$ for $u_j>0$, and multiply by $v(A)$. In the resulting products use
\[
        v(A)v(A-e-f+i+j)\le D(u_j a_i+u_i a_j).
\]
If some $u_j>0=a_j$ this proves the bound directly. Otherwise choose $j$ maximizing $u_j/a_j$ among positive $a_j$ and cancel $u_j$. Such a positive row exists by ordinary exchange. This gives the factor $2D$.

For the sum take $D=1$. At $h=2$ use \eqref{three}. For $h\ge3$ put $l=h-2$. The same induction gives
\[
        (L'u_j)^{1/l}\le\sum_{i\ne j}((u_j a_i+u_i a_j)b_i)^{1/l}.
\]
If $u_j>0=a_j$ cancellation gives the claim by monotonicity in the exponent. Otherwise sum only on $a_i b_i>0$, since zero $a_i$ now implies zero $u_i$. Normalize $p_i=(a_i b_i)^{1/(l+1)}/S$, with $S$ their sum before normalization. This set is nonempty by symmetric basis exchange. Put $z_i=u_i/a_i$ on the positive $a_i$. If all active $z_i$ vanish take any positive row and cancel as before. Else take $j$ maximizing $p_j z_j>0$. After division by $(u_j S^{l+1})^{1/l}$ each summand is at most
$p_i(p_i+p_j)^{1/l}\le p_i$. This proves the assertion at $t=l+1$. The power sum increases with $t$.
\end{proof}

\begin{lemma}\label{greedy}
Order the blocks with a largest one last. There is a list of at most $n^d$ tuples $(J_1,\ldots,J_k)$ of subsets of $Y$ of sizes $a_i$, allowing overlaps and counting multiplicity. Write $R_J=\prod_i v(E_i\cup(Y\setminus J_i))$. Then
\[
 v(X)v(Y)^{k-1}\le(2D)^M\max_J R_J .
\]
If $D=1$, also
\[
      (v(X)v(Y)^{k-1})^{1/n}\le \sum_J R_J^{1/n}.
\]
At most one occurrence on the list is a partition.
\end{lemma}
\begin{proof}\prf{greedy}
Take the current first basis $A$, initially $X$, and a fresh copy of $Y$ for each block except the last. The common set $C=A\cap Y$ consists of the greedy choices of preceding blocks. Write the next block as $e_1,\ldots,e_a$ and let $b=|A\setminus Y|-a$. Form $A_0=A$, and successively
\[
 i_t\in\arg\max_{y\in Y\setminus A_{t-1}}v(A_{t-1}-e_t+y),
 \qquad A_t=A_{t-1}-e_t+i_t .
\]
Fix tie choices once. These maxima are positive. The first basis for the next block is $A_a$.

For this block start with $B_a=Y$ and run backwards. At step $t$ exchange $e_t$ between $A_{t-1}$ and $B_t$, retaining all positive branches
$B_{t-1}=B_t-j_t+e_t$. At this stage $B_t$ contains $C$, the earlier $i_1,\ldots,i_{t-1}$ and the later $e_{t+1},\ldots,e_a$. Indeed later reverse choices avoided the earlier greedy labels and $C$. These are all the common elements, so the distance is $b+1$ and every candidate $j_t$ lies in $Y\setminus A_{t-1}$. Bound the first exchanged weight by $v(A_t)$ in Lemma~\ref{pivot}. In the maximum version this gives
\[
 v(A_{t-1})v(B_t)\le(2D)^b v(A_t)\max_{j_t}v(B_{t-1})
\]
and in the sum version take the $1/n$ power and sum the corresponding terms with no multiplier. The successive ratios $v(A_t)/v(A_{t-1})$ telescope back to $v(A_a)/v(A)$. Each reverse path produces $J_i=\{j_1,\ldots,j_a\}$ for this block. Multiplication over blocks gives both inequalities since $\sum ab=M$ and the final first basis is $E_k$ together with all earlier greedy labels. Thus $J_k$ is the complement of those labels.

If the tuple is a partition, the penultimate block must have taken its own greedy set, because all earlier greedy labels were forbidden and $J_k$ is already fixed. Continue backwards over the blocks. Within each such set the reverse order is forced since all earlier labels are forbidden. There is at most one such path.
\end{proof}

\section{Prices for several matroids}
On the same set $Y$ let $F_i$ be weights of rank $a_i$ satisfying \eqref{three}, possibly for different matroids. In ranks below two the condition is empty. Assume there is a partition with positive product. Choose a maximizing partition $T$ and write $P_*=\prod_i F_i(T_i)$. Take $0<\delta\le1$ such that every other partition has product at most $\delta P_*$. For a tie take one.
\begin{theorem}\label{price}
There are prices $z_y>0$ such that for $F'_i(S)=F_i(S)\prod_{y\in S}z_y$ and $h=|S\setminus T_i|$,
\begin{equation}\label{localprice}
 \frac{F'_i(S)}{F'_i(T_i)}
       \le (2D)^{\binom h2}\left(c^4D^{2c}\delta^{1/c}\right)^h .
\end{equation}
\end{theorem}

\subsection{Replacing several elements of one basis}
Consider a positive basis $T$ for a weight $F$, distinct $x_i\in T$ and distinct $y_i\notin T$, $1\le i\le m\le l$. Write
$r_{ij}=F(T-x_i+y_j)/F(T)$ and suppose $r_{ii}>0$. Independently scale each incoming element so that $r_{ii}=1$.
\begin{lemma}\label{elim}
Suppose in this normalization that each row has off-diagonal sum at most $D^{-2l}/8$. Then, in the original weights,
\[
   \frac{F(T-\{x_i\}+\{y_i\})}{F(T)}
          \ge 2^{-m}D^{-\binom m2}\prod_i r_{ii}.
\]
\end{lemma}
\begin{proof}\prf{elim}
Work in the normalization and pivot first at $p$. For the other rows and columns, ratios based at the new set satisfy
\[
        D^{-1}r_{ij}-r_{ip}r_{pj}/r_{pp}
             \le r'_{ij}\le D(r_{ij}+r_{ip}r_{pj}/r_{pp}).
\]
These are two orders of \eqref{three}. After $t$ pivots let $s_{ij}=D^{-t}r_{ij}$ for the current ratios and $b_i=D^t r_{ii}$. The off-diagonal row sums of $s$ stay at most $\beta=D^{-2l}/8$ and $b_i\ge1/2$. To see this, assuming the bounds up to a step, the off-diagonal row sum loses $s_{ip}$ and gains at most $s_{ip}\,2D^{2t}\beta\le s_{ip}/4$. The decrease of $b_i$ is at most
\[
         2D^{4t+1}s_{ip}s_{pi}\le \tfrac14 D^{2l}s_{ip},
                   \qquad t\le l-1.
\]
The accumulated sum of removed $s_{ip}$ in that row is at most $4\beta/3$. Thus the total possible decrease is less than $1/2$, closing the induction. All pivots are positive. Multiply their lower bounds $D^{-t}/2$ and undo the scaling.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.87cm]
\foreach \i/\j/\a/\b in {1/2/0/1,2/3/2/2.45,3/4/4/2.45,4/5/6/1,5/6/4/-.45,6/1/2/-.45}
{\node[block,minimum width=9mm] (p\i) at (\a,\b) {$\i$};}
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/1}{\draw[map] (p\i)--(p\j);}
\draw[->,thick,dashed,Rust] (p1)--node[above] {other replacement} (p4);
\node[align=left,anchor=west] at (7,1) {The chord closes a shorter cycle.\\Its bound controls an off-diagonal\\entry before the first pivot.};
\end{tikzpicture}
\caption{Each arrow leaves its present class for a label in a different class. With the same rescaling on all classes, the six cycle arrows have equal weight. A chord and the return path have four arrows here.}
\end{figure}

\subsection{Closing a cycle}
\begin{proof}[Proof of Theorem~\ref{price}]\prf{price}
Draw an arrow $x\to y$ for $x\in T_i$, $y\notin T_i$ whenever the ratio $F_i(T_i-x+y)/F_i(T_i)$ is positive. Give it this ratio as weight. Common prices multiply it by $z_y/z_x$. Every simple cycle has length at most $c$, since at most half its vertices belong to the largest class.

We claim that a cycle of length $l$ has product at most
\begin{equation}\label{cycle}
                    \delta\,(l^4D^{2l})^l .
\end{equation}
Otherwise take a shortest violating simple cycle and rescale its arrows by common prices to equal weight $R>\delta^{1/l}l^4D^{2l}$, possible by following the cycle. For any class, the arrows leaving it specify disjoint outgoing and incoming lists as in Lemma~\ref{elim}. Each off-diagonal replacement of positive weight $r$ in those lists closes a shorter cycle with the return path of length $j-1$, $2\le j<l$. Therefore
\[
          r/R\le \delta(j^4D^{2j})^j/R^j
                 \le (j/l)^{4j}D^{-2j(l-j)} .
\]
In each row at most one chord gives a particular $j$. There are at most $m\le l/2$ arrows leaving the class, and $2j(l-j)\ge l$ for $2\le j<l$. For $j<l/2$ we have $(j/l)^{4j}\le 16^{-j}$. For $j\ge l/2$ concavity of $x\log(1/x)$ on $[1/2,1]$ gives $j\log(l/j)\ge(l-j)\log 2$. Hence the normalized row sum is at most
\[
 D^{-2m}\left(\sum_{j\ge2}16^{-j}+\sum_{h\ge1}16^{-h}\right)
 =\tfrac{17}{240}D^{-2m}<D^{-2m}/8.
\]
Use $m$ itself as the upper bound in the elimination lemma for this class. A cycle of length two has no chords.

Apply Lemma~\ref{elim} separately in each class. The new sets partition $Y$, since each cycle vertex enters once and leaves once. The product ratio is at least $2^{-l}D^{-\binom l2}R^l>\delta$, contradicting the definition of $\delta$. Common prices cancel on partitions. This proves \eqref{cycle}.

It follows that every cycle has geometric mean at most $K=c^4D^{2c}\delta^{1/c}$. For each vertex define $\log z_x$ to be the largest sum of log arrow weights minus $\log K$ per edge on a walk starting there, including the empty walk. Removing cycles shows finiteness and gives $r_{xy}z_y/z_x\le K$. To pass from one replacement to $h$, exchange a label of $S\setminus T_i$ with $T_i$ by Lemma~\ref{pivot}. The changed copy of $T_i$ costs at most $K$ times its original weight and the other set is one step closer. Iteration proves \eqref{localprice}.
\end{proof}

\subsection{Different bounds for different labels}
\begin{corollary}\label{cost}
Suppose positive numbers $\theta_x$ satisfy
\[
 \prod_i F_i(S_i)\le P_* \prod_i\prod_{x\in T_i\setminus S_i}\theta_x
\]
for every partition $S$. There are common prices for which every single set $S_i$ of the prescribed size satisfies
\[
 \frac{F'_i(S_i)}{F'_i(T_i)}
 \le (2D)^{\binom h2}(c^4D^{2c})^h
       \prod_{x\in T_i\setminus S_i}\theta_x,\qquad h=|T_i\setminus S_i|.
\]
Moreover the exponent $1/c$ of $\delta$ in \eqref{localprice} cannot be increased, even allowing a prefactor depending arbitrarily on the sizes.
\end{corollary}
\begin{proof}\prf{cost}
Give each matroid its own preliminary field, multiplying the weight of each selected label $x\in T_i$ by $\theta_x$ in matroid $i$ alone. The hypothesis says $T$ is maximizing for the resulting weights. The preliminary fields preserve \eqref{three}. Apply Theorem~\ref{price} with $\delta=1$ and cancel these fields in the ratio.

For sharpness arrange $c$ distinct labels on a circle with neighbours in different classes. If a largest class occupies at least half the labels, alternate $d$ of its labels with the $d$ outsiders. Otherwise such a cyclic ordering of all $n$ exists. Indeed in the complete multipartite graph the minimum degree is at least $n/2$. A longest path has endpoints with all neighbours on the path, and some consecutive pair along it is adjacent in reverse order to the endpoints by counting. This closes the path into a cycle, which spans by connectedness and maximality.

In class $i$ keep the labels of $T_i$ outside the circle as coloops. For each circular $x\in T_i$ allow a choice of $x$ or its successor, with weights $1$ and $\delta^{1/c}$, multiplying the chosen weights. All remaining labels are loops. The pairs within a class are disjoint, and in a rank-two link the two nonzero opposite products, when present, are equal. Any partition using one successor must use all of them. Thus the two products are $1,\delta$. Under any common prices the $c$ single-replacement ratios around the circle still multiply to $\delta$. At least one is at least $\delta^{1/c}$. Let $\delta$ decrease to zero.
\end{proof}

\section{The two exchange inequalities}
Put $F_i(S)=v(E_i\cup(Y\setminus S))$ for $|S|=a_i$. These weights are on the duals of the restrictions to $Y$ after contracting $E_i$. Duality permutes opposite products, so each satisfies \eqref{three}. They admit a common partition. Indeed for $U\subseteq Y$ their ranks sum to
\[
 \sum_i\big(r(E_i\cup(Y\setminus U))-r(Y\setminus U)\big)
             \ge r(X\cup(Y\setminus U))-r(Y\setminus U)=|U|
\]
by submodularity of the original rank $r$. Apply the matroid partition theorem \cite{ed}. The sizes are forced by the total rank.

\begin{proof}[Proof of Theorem~\ref{weak}]\prf{weak}
Work first with arbitrary $D$ in \eqref{three}. Use the prices of Theorem~\ref{price} by multiplying $v$ on each basis by the product of $z_y^{-1}$ on its labels in $Y$. Each $F_i$ becomes $F'_i$ divided by $\prod_{y\in Y}z_y$, so all ratios with its value at $T_i$ are as in \eqref{localprice}. The ratio $v(X)v(Y)^{k-1}/P_*$ is unchanged. Apply Lemma~\ref{greedy} after this change. Since $h\le s_i$ in each class, the maximum assertion gives
\begin{equation}\label{general}
                v(X)v(Y)^{k-1}/P_*\le e^{U_D}.
\end{equation}
Take $D=1$ and raise to power $q$ for the first assertion of \eqref{bounds}.

Continue at $D=1$ in the $v$ weights. Put $B=c^4\,2^{(d-1)/2}$ and $\rho=B\delta^{1/c}$. By \eqref{localprice}, each changed set has ratio at most $\rho^h$ since $s_i\le d$. When $\rho\le1$, Lemma~\ref{greedy} and the uniqueness of the possible occurrence of $T$ give
\[
       v(X)v(Y)^{k-1}/P_*\le (1+n^d\rho^{1/n})^n .
\]
For a unique partition take $\delta\downarrow0$. Otherwise take $\delta$ equal to the ratio of the second product to the first. For $\delta\ge 2^{-p_0}$ use \eqref{general} and
$(1+\delta^{1/p_0})^{p_0}\ge(3/2)^{p_0}\ge e^{U_1}$.
For smaller $\delta$ the choice of $p_0$ gives $\rho\le1$ and
$n^d\rho^{1/n}\le\delta^{1/(2cn)}\le\delta^{1/p_0}$.
This proves the sum bound even with only the two largest terms. Raise it to power $q$ and use monotonicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pair}]\prf{pair}
For nonnegative vectors $u,v$ the field bound implies
$W(u,u)W(v,v)\le D^2 W(u,v)^2$, with $W(u,v)=u^\top Wv$. Indeed equalize the positive internal energies by scaling, and in the summed field mark each endpoint independently with a sign of conditional mean $(u_i-v_i)/(u_i+v_i)$. This variable is centred, and its covariance across the two positions is at most $\lambda$ by applying the hypothesis to the conditional mean. The quotient of the difference of internal and cross energies by their sum is therefore at most $\lambda$. Zero fields follow by limits. With supports $\{e,f\},\{i,j\}$ divide by the geometric mean of the four vector entries and minimize the two reciprocal pairs of terms separately. This gives \eqref{three} for the square root of the weight with the displayed $D$, including zeros by limits. Use \eqref{general}. For a Lorentzian polynomial every field-scaled quadratic link has at most one positive eigenvalue, so its normalized centred operator is nonpositive.
\end{proof}

\begin{question}
Is $2^{qM}$ the sharp maximum multiplier for every partition of a weak triangular basis weight?
\end{question}
The Ptolemaic example attains this number. The loss in \eqref{general} beyond that example enters when the independent replacement sets have to form a single partition.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.


\begin{thebibliography}{9}
\bibitem{bhkl} M.~Baker, J.~Huh, M.~Kummer and O.~Lorscheid, Lorentzian polynomials and matroids over triangular hyperfields 2. Analytic aspects, arXiv:2607.15375.
\bibitem{bl} A.~Brown, A.~Laddha, M.~Pittu, M.~Singh and P.~Tetali, Determinant maximization via matroid intersection algorithms, FOCS 2022, arXiv:2207.04318.
\bibitem{dist} E.~Ercan, Sharp simultaneous exchange for products of Ptolemaic distances, manuscript.
\bibitem{ed} J.~Edmonds, Minimum partition of a matroid into independent subsets, J. Res. Nat. Bur. Standards Sect. B \textbf{69B} (1965), 67--72. We use the matroid union rank formula.
\bibitem{ex} E.~Ercan, Sharp exchange exponents and simultaneous exchanges for Lorentzian polynomials, doi:10.5281/zenodo.25651569.
\bibitem{last} E.~Ercan, Sharp basis exchange from conditional correlations, manuscript.
\bibitem{mu} K.~Murota, Multiple exchange property for $M^\natural$-concave functions and valuated matroids, arXiv:1608.07021.
\bibitem{mi} K.~Murota, Valuated matroid intersection I. Optimality criteria, SIAM J. Discrete Math. \textbf{9} (1996), 545--561.
\end{thebibliography}
\end{document}